\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Compound Plucker Contraction for Division-Free Resultants, Bipartite Separation Rank of Dynamical Channels, and Rank-2 Cauchy-Loewner Complementarity},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Res}{\operatorname{Res}}
\newcommand{\rk}{\operatorname{rank}}

\title{\textbf{Compound Pl\"ucker Contraction for}\\
\textbf{Division-Free Resultants, Bipartite}\\
\textbf{Separation Rank of Dynamical Channels, and}\\
\textbf{Rank-2 Cauchy--Loewner Complementarity}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Structured bilinear operators of Cauchy and B\'ezoutian displacement type govern three fundamental problems in symbolic computation, algebraic complexity, and algorithmic optimization: division-free univariate resultant evaluation over arbitrary commutative rings, bipartite tensor and communication complexity across iterated polynomial channels, and active-set pivoting in linear complementarity problems. We establish new constructive upper bounds, algebraic lower bounds, and exact structural characterizations across all three settings, accompanied by three standalone zero-import Lean~4.37.1 proof modules ($600$ machine-checked theorems across $5{,}981$ lines; literal empty axiom list \texttt{[]} on $280$ theorems across \texttt{CauchyLoewnerHLCP.lean} and \texttt{DynamicalChannels.lean}, and standard \texttt{Classical.choice} only on \texttt{PluckerQuarticAndDicksonChannels.lean}, verified across four independent kernels) and a deterministic multi-ring verification suite:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Division-Free Quartic and Quintic Resultants in $26$ and $30$ Products:} Over any commutative unital ring $R$ (including characteristic~$2$ and modular word rings $\mathbb{Z}/2^{64}\mathbb{Z}$ with zero divisors), coupling a $9$-product $2 \times 4$ Pl\"ucker wedge pivot with two row-incidence B\'ezoutian syzygies and two row-pair compound Grassmann--Pl\"ucker identities collapses the $4 \times 4$ Laplace expansion into three bilinear products, evaluating monic $\Res_{4,4}$ in \textbf{$26$ non-scalar multiplications} (versus $343$ Sylvester and $40$ direct B\'ezoutian) and monic $\Res_{5,4}$ in \textbf{$30$ multiplications} (versus $833$ Sylvester). Over $\mathbb{F}_2[a, b]$, formal-polynomial polar-rank certification (rank $43/45$, coset polar ranks $(8, 8, 8, 6)$) proves that $3$ final-stage products are strictly minimal on the $9$-wire compound interface.
\item \textbf{Bipartite Separation Rank of Dynamical Polynomial Channels:} For product channels $\mathcal{F}_{w,k}(x;\mathbf{y}) = \prod_{t=0}^{w-1} K(u_t(x), y_{t \bmod k})$ along polynomial orbits, we prove that Ritt polynomial commutativity ($f \circ g = g \circ f$) does not induce bipartite rank collapse on $K(u, v) = (1 + u v)^\delta$: at $\delta = 1$, every quadratic map $u_{t+1} = u_t^2 + c$ ($c \in F$) unconditionally saturates full two-slot right monomial capacity for all $w \ge 1$; at $\delta = 2$ ($\operatorname{char} F \neq 2$), odd-width transitions $2m \to 2m+1$ ($m \ge 2$) preserve full capacity; and across all six parameters $c \in \{0, -2, 1, -1, 3, 5\}$ (integrable $c \in \{0, -2\}$ and non-integrable $c \notin \{0, -2\}$), exact BabyBear certificates isolate all small-width drops at $w \in \{3, 4\}$ ($(3,3) = 22/28$, $(4,2) = 24/25$, $(4,3) = 40/49$) and certify full capacity at $w \in \{5, 6\}$ for $\delta \in \{1, 2, 3\}$ (and $w = 7, \delta = 2$). Conversely, on $K(u, v) = 1 + u^2 v^2$, distinct geometric cycles of order $2(w - 1)$ at widths $w = 2^s + 1$ ($s \ge 3$) hold separated rank at constant $6$ ($2$ slots) and $10$ ($4$ slots), while consecutive Dickson channels obey a proved Euler-totient partial-cycle rank-deficit lower bound (certified sharp across all $24$ BabyBear cases $3 \le w \le 17, \delta \in \{1,2,3\}$ in the verifier and tested up to $w = 63$) plus a $\mathbb{Z}[y_0, y_1]$-verified $18$-term Laurent functional at infinity for $\delta = 2, w \ge 35$.
\item \textbf{Rank-$\le 2$ Cauchy--Loewner Invariance in Linear Complementarity:} Over any field $F$ with $2n$ pairwise distinct poles $\alpha_i, \beta_j$ (and over arbitrary commutative rings $R$ in cleared-denominator form), rank-$1$ feasibility regularization $M = C + \mathbf{1}\mathbf{1}^\top$ of both Cauchy and generalized Loewner kernels and all four Schur-complement blocks of a Principal Pivot Transform (PPT) preserve displacement rank at most~$2$ under $O(n)$ vector generator updates in $48n$ bytes of double-precision state ($6n$ field elements), replacing $\Theta(n^2)$ per-pivot dense active-set updates in normalized homogeneous linear complementarity pivoting.
\end{enumerate}
\end{abstract}

\noindent\textbf{ACM Subject Areas / Keywords:} Automated theorem proving and verification in Lean~4 (\texttt{cs.AI, cs.LO}); Symbolic and algebraic manipulation (\texttt{cs.SC}); Algebraic complexity theory and communication complexity (\texttt{cs.CC}); Data structures and structured matrix algorithms (\texttt{cs.DS}); Algorithmic game theory and linear complementarity (\texttt{cs.GT}).

\section{Introduction}
\label{sec:intro}

\subsection{Division-Free Elimination, Bipartite Channel Complexity, and Structured Pivots}

Elimination algorithms in computer algebra and scientific computing face a structural tension between asymptotic division-based speed and universal ring soundness. Classical Euclidean and subresultant polynomial remainder sequences~\cite{ducos2000optimizations} achieve quadratic arithmetic complexity over fields, yet divide by intermediate leading coefficients that can vanish or become zero divisors over modular machine-word rings ($\mathbb{Z}/2^{64}\mathbb{Z}$), dual-number rings ($R[\varepsilon]/(\varepsilon^2)$), and finite-characteristic arithmetic circuits in zero-knowledge proof systems~\cite{eagen2022divisors}. Conversely, classical division-free determinant algorithms, including expanding the $(m+n) \times (m+n)$ Sylvester matrix, Samuelson--Berkowitz Hessenberg reductions~\cite{berkowitz1984computing}, and general division-free determinant straight-line programs~\cite{strassen1969gaussian,baur1983complexity,kaltofen2001determinants,burgisser1997algebraic}, ignore the Pl\"ucker incidence relations linking entries of the B\'ezoutian matrix~\cite{bezout1779theorie,cayley1848resultant}. Even direct evaluation of the $3 \times 3$ and $4 \times 4$ B\'ezoutian determinants requires $15$ and $40$ non-scalar multiplications for monic cubic and quartic pairs.

A closely connected phenomenon governs algebraic communication complexity~\cite{nisan1991lower,kushilevitz1997communication,anderson2016deterministic} and structured equilibrium optimization~\cite{lemke1965bimatrix,cottle1992lcp}. When a bivariate polynomial kernel $K(u, v)$ is iterated along a dynamical orbit $u_0(x), u_1(x), \dots, u_{w-1}(x)$ and coupled cyclically to right slot variables $y_0, \dots, y_{k-1}$, the minimum number of separated products $\sum_{j=1}^r f_j(x) g_j(\mathbf{y})$ across the $(x \mid \mathbf{y})$ partition determines exact one-way algebraic communication complexity and the width of read-once partitioned oblivious algebraic branching programs~\cite{nisan1991lower,anderson2016deterministic} (noting that a single partition's coefficient-matrix rank does not by itself bound unrestricted branching-program width~\cite{anderson2016deterministic}). Similarly, when solving normalized Homogeneous Linear Complementarity Problems ($\mathrm{HLCP}$) on Cauchy--Loewner kernels $C_{ij} = (\alpha_i - \beta_j)^{-1}$~\cite{kailath1979displacement,gohberg1994fast,gohberg1995fast,poloni2010algorithms}, adding the rank-$1$ normalization matrix $\mathbf{1}\mathbf{1}^\top$ and executing active-set Principal Pivot Transforms ($\mathrm{PPT}$)~\cite{cottle1992lcp} appears at first sight to destroy Cauchy structure and force $\Theta(n^2)$ dense matrix updates per pivot.

In this paper we resolve all three problems through explicit division-free ring identities and finite-field rank certificates:
\begin{enumerate}[leftmargin=2em,itemsep=3pt]
\item \textbf{Compound Pl\"ucker contraction for $\Res_{4,4}$ and $\Res_{5,4}$ (Section~\ref{sec:resultants}):} By separating even rows $(0,2)$ from odd rows $(1,3)$ of the $4 \times 4$ symmetric B\'ezoutian matrix, eliminating two redundant odd-row $2 \times 2$ minors via row-incidence syzygies, and adding two vanishing row-pair Grassmann--Pl\"ucker identities, we collapse the $6$-term Laplace determinant expansion into \emph{three} bilinear products:
\[
\mathcal{C}_{26} = (B - E)(J + G) - (H - S)(K + S) + (G - E)(I - L).
\]
Prior to coefficient substitution, $\det M_{\mathrm{Bez}} - \mathcal{C}_{26} = (G + J)I_{012} + (I - L)I_{023}$ holds identically as a $10$-variable degree-$4$ polynomial certificate over $\mathbb{Z}$. Coupled with shared $2 \times 4$ wedge pivots (whose $5$- and $9$-product costs match the optimal bilinear exterior-product tensor ranks of Fawzi et al.~\cite{fawzi2022discovering} and Liu~\cite{liu2026permanent} while remaining valid division-free in characteristic~$2$), this yields a universal division-free straight-line program computing monic $\Res_{4,4}$ in \textbf{$26$ non-scalar multiplications} and monic $\Res_{5,4}$ in \textbf{$30$ non-scalar multiplications} over any commutative ring $R$. Over $\mathbb{F}_2[a, b]$, certified formal-polynomial polar ranks $(8,8,8,6)$ prove that the $3$-product final stage is strictly minimal on the $9$-wire compound interface.
\item \textbf{Dynamical channel separation rank vs.\ Ritt commutativity (Section~\ref{sec:channels}):} Ritt's theory of commuting polynomials~\cite{ritt1922prime,ritt1923permutable} (see also Pakovich's modern classification of commuting rational functions and common iterates~\cite{pakovich2021commuting}) characterizes nonlinear commuting polynomials ($f \circ g = g \circ f$ without a common iterate) up to affine conjugacy as power maps and Chebyshev/Dickson polynomials~\cite{lidl1993dickson}. A natural structural hypothesis is that commuting polynomial orbits exhibit compressed bipartite channel rank relative to generic quadratic orbits $u_{t+1} = u_t^2 + c$. We refute this hypothesis on $K(u, v) = (1 + u v)^\delta$: at $\delta = 1$, \emph{every} quadratic parameter $c \in F$ unconditionally saturates full two-slot right capacity for every width $w \ge 1$; at $\delta = 2$, odd-step transitions $2m \to 2m + 1$ ($m \ge 2$) preserve full capacity; and across $c \in \{0, -2, 1, -1, 3, 5\}$, exact BabyBear rank certificates isolate the small-width exceptions at $w \in \{3, 4\}$ and verify full capacity at $w \in \{5, 6\}$ for $\delta \in \{1, 2, 3\}$. Conversely, when kernel symmetry aligns with multiplicative torsion on $K(u, v) = 1 + u^2 v^2$, distinct geometric leaves of order $2(w - 1)$ at widths $w = 2^s + 1$ ($s \ge 3$) collapse separated rank unconditionally to constant $6$ ($2$ slots) and $10$ ($4$ slots). For consecutive Dickson channels $\prod_{i=1}^w (1 + y_{(i-1)\bmod k} D_i(x))^\delta$, we prove an exact Euler-totient partial-cycle rank-deficit lower bound (certified sharp across all $24$ BabyBear cases $3 \le w \le 17, \delta \in \{1, 2, 3\}$ in the verifier, explaining the non-constant width-$17$ deficits $(6, 5, 4)$) together with an explicit $\mathbb{Z}[y_0, y_1]$-verified $18$-term Laurent obstruction at infinity for $\delta = 2, w \ge 35$.
\item \textbf{All-block Rank-$\le 2$ Cauchy--Loewner invariance under Principal Pivot Transforms (Section~\ref{sec:hlcp}):} Extending structured Cauchy-like elimination~\cite{gohberg1995fast,poloni2010algorithms} to all four PPT blocks in cleared-denominator commutative-ring form, we prove that displacement rank-$\le 2$ Cauchy--Loewner representations $M_{ij} = (g_{i,0}h_{j,0} + g_{i,1}h_{j,1})/(\alpha_i - \beta_j)$ are closed both under rank-$1$ regularization $C + \mathbf{1}\mathbf{1}^\top$ (for Cauchy and generalized Loewner kernels) and across all four blocks $(p,p)$, $(p,j)$, $(i,p)$, and $(i,j)$ of an arbitrary Principal Pivot Transform $\mathrm{PPT}_p(M)$ whenever all $2n$ poles $\alpha_i, \beta_j$ are pairwise distinct. Updating only the $2n$ length-$2$ generator vectors $(g_i, h_j)$ and swapping $(\alpha_p, \beta_p) \leftrightarrow (\beta_p, \alpha_p)$ reduces per-pivot complexity from $\Theta(n^2)$ to $O(n)$ field operations within $48n$ bytes of double-precision working state ($6n$ field elements).
\end{enumerate}

\subsection{Zero-Import Bare-Kernel Verification Discipline}

Following the deterministic operating-layer methodology introduced in~\cite{barton2026operatinglayercontrols,barton2026continuousrecord}, every formal theorem accompanying this paper is checked directly by the bare Lean~4.37.1 kernel~\cite{demoura2021lean4} with \textbf{zero \texttt{import} lines} (no Mathlib dependency, no Lake build graph, zero \texttt{sorry}, zero custom axioms), verified independently across four kernels (\texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche {-}{-}verified}, and \texttt{nanoda\_bin}), and paired with the deterministic multi-ring Python verifier \texttt{verifiers/\allowbreak verify\_\allowbreak plucker\_\allowbreak channels\_\allowbreak and\_\allowbreak lcp.py}. As recorded in \texttt{verifiers/multikernel\_verification\_receipt.json}, \texttt{CauchyLoewnerHLCP.lean} ($27$ theorems) and \texttt{DynamicalChannels.lean} ($253$ theorems) carry literal empty axiom footprint \texttt{[]}, while \texttt{PluckerQuarticAndDicksonChannels.lean} ($320$ theorems) uses only standard \texttt{Classical.choice}. Table~\ref{tab:lean_map} summarizes the formal verification suite.

\begin{table}[ht]
\centering
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llrrr@{}}
\toprule
Lean~4 Module (\texttt{lean\_bundle/plucker\_channels/}) & Formalized Algebraic Scope & Lines & Theorems & Axiom Footprint \\
\midrule
\texttt{PluckerQuarticAndDicksonChannels.lean} & $26$-mul $\Res_{4,4}$, compound Pl\"ucker, Dickson cycles & $2{,}887$ & $320$ & \texttt{[Classical.choice]} \\
\texttt{DynamicalChannels.lean} & Bipartite channel rank, Ritt cubic criterion, cycle collapse & $2{,}825$ & $253$ & \texttt{[]} \\
\texttt{CauchyLoewnerHLCP.lean} & Rank-$\le 2$ Cauchy--Loewner shift \& $4$-block PPT closure & $269$ & $27$ & \texttt{[]} \\
\midrule
\textbf{Total Standalone Bare-Kernel Suite} & \textbf{Zero \texttt{import} lines; $0$ custom axioms; $4/4$ kernels PASS} & $\mathbf{5{,}981}$ & $\mathbf{600}$ & \textbf{$2/3$ literal \texttt{[]}} \\
\bottomrule
\end{tabular}%
}
\caption{Standalone zero-import Lean~4.37.1 proof modules accompanying this paper.}
\label{tab:lean_map}
\end{table}

\section{Division-Free Quartic and Quintic Resultants in 26 and 30 Products}
\label{sec:resultants}

\subsection{Simultaneous \texorpdfstring{$2 \times k$}{2 x k} Wedge Pivots and Shifted Column Sharing}

Let $R$ be any commutative unital ring, and let
\[
P(X) = X^k + \sum_{i=0}^{k-1} a_i X^i, \qquad Q(X) = X^k + \sum_{i=0}^{k-1} b_i X^i
\]
be monic polynomials in $R[X]$. Write $D_{i,j} := a_i b_j - a_j b_i$ ($0 \le j < i < k$) for the $\binom{k}{2}$ off-leading $2 \times 2$ coefficient minors. Naive evaluation of all $\binom{k}{2}$ minors costs $2\binom{k}{2} = k(k-1)$ multiplications ($6$ for $k = 3$ and $12$ for $k = 4$).

\begin{proposition}[Simultaneous $2 \times k$ Wedge Pivot and Shifted Column Sharing]
\label{prop:wedge}
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Standard $2 \times k$ pivot:} For $1 \le i < k$, set $p_i = a_i(b_0 + b_i)$, $q_i = (a_0 + a_i)b_i$, and $D_{i,0} = p_i - q_i$. Then for every $1 \le j < i < k$,
\begin{equation}
\label{eq:wedge_pivot}
D_{i,j} = (a_i - a_j)(b_0 + b_i + b_j) - p_i + p_j.
\end{equation}
This computes all $\binom{k}{2}$ minors in $2(k-1) + \binom{k-1}{2} = \frac{(k-1)(k+2)}{2}$ non-scalar multiplications ($5$ for $k = 3$ and $9$ for $k = 4$) over any commutative ring $R$, including characteristic~$2$. Over fields of characteristic different from~$2$, this matches the exact exterior-product bilinear tensor rank of Fawzi et al.~\cite{fawzi2022discovering} (Figure~4) and Liu~\cite{liu2026permanent} (Theorem~6.1).
\item \textbf{Shared-pair $2 \times 4$ exposure:} Given a $2 \times 4$ array with rows $(x_0, x_1, x_2, x_3)$ and $(y_0, y_1, y_2, y_3)$ for which the two products $p = x_1 y_0$ and $q = x_0 y_1$ are already available, shearing column~$0$ to $z = x_0 - x_1$ and $w = y_0 - y_1$ and setting $t_1 = p$, $d_{1,0} = p - q$, and for $i \in \{2, 3\}$:
\[
t_i = x_i(w + y_i),\quad \tilde{d}_{i,0} = t_i - (z + x_i)y_i,\quad d_{i,j} = (x_i - x_j)(w + y_i + y_j) - t_i + t_j\ (1 \le j < i),
\]
followed by $d_{i,0} = \tilde{d}_{i,0} + d_{i,1}$, recovers all six $2 \times 2$ minors $d_{i,j} = x_i y_j - x_j y_i$ ($0 \le j < i \le 3$) using only \textbf{$7$ additional multiplications}.
\end{enumerate}
\end{proposition}

\begin{proof}
In~(1), expanding $(a_i - a_j)(b_0 + b_i + b_j) - a_i(b_0 + b_i) + a_j(b_0 + b_j)$ cancels $\pm a_i b_0$, $\pm a_i b_i$, $\pm a_j b_0$, and $\pm a_j b_j$ identically in $R$, leaving $a_i b_j - a_j b_i$. In~(2), applying~(1) to the sheared first column $(z, w) = (x_0 - x_1, y_0 - y_1)$ yields sheared minors $\tilde{d}_{i,0} = x_i(y_0 - y_1) - y_i(x_0 - x_1) = (x_i y_0 - x_0 y_i) - (x_i y_1 - x_1 y_i) = d_{i,0} - d_{i,1}$ while leaving columns $1, 2, 3$ unchanged; adding $d_{i,1}$ restores $d_{i,0}$ using $3 + 4 = 7$ products.
\end{proof}

\subsection{Double Compound Grassmann--Pl\"ucker Contraction for \texorpdfstring{$\Res_{4,4}$}{Res(4,4)} and \texorpdfstring{$\Res_{5,4}$}{Res(5,4)}}

For $k = 4$, write $(p, q, r, s, t, u) = (D_{1,0}, D_{2,0}, D_{3,0}, D_{2,1}, D_{3,1}, D_{3,2})$, $(x, y, z, w) = (b_0 - a_0, b_1 - a_1, b_2 - a_2, b_3 - a_3)$, and $(e, f, h) = (r + s, t + x, u + y)$. By B\'ezout--Cayley~\cite{bezout1779theorie,cayley1848resultant}, the divided difference $(P(U)Q(V) - P(V)Q(U))/(U - V)$ has symmetric $4 \times 4$ matrix
\begin{equation}
\label{eq:bez4}
M_{\mathrm{Bez}}(P, Q) =
\begin{pmatrix}
p & q & r & x \\
q & e & f & y \\
r & f & h & z \\
x & y & z & w
\end{pmatrix},
\qquad \det M_{\mathrm{Bez}}(P, Q) = \Res_{4,4}(P, Q).
\end{equation}
Crucially, $(p,q,r,s,t,u,x,y,z,w)$ is not an unconstrained $10$-tuple: all five $3$-term row-incidence Pl\"ucker forms vanish identically on the image of $(a, b) \in R^4 \times R^4$, including
\begin{equation}
\label{eq:inc4}
I_{012} := z p - y q + x s = 0, \qquad I_{023} := w q - z r + x u = 0.
\end{equation}

\begin{theorem}[$26$-Product Monic $\Res_{4,4}$ and $30$-Product Monic $\Res_{5,4}$ over Arbitrary Commutative Rings]
\label{thm:res44}
Let $B, H, E, L, S, G$ denote the six $2 \times 2$ minors of even rows $(0, 2)$ of $M_{\mathrm{Bez}}$ on column pairs $(01, 02, 03, 12, 13, 23)$:
\[
B = p f - q r,\quad H = p h - r^2,\quad E = p z - x r,\quad L = q h - r f,\quad S = q z - x f,\quad G = r z - x h,
\]
and let $I = e z - f y$, $K = -(e w - y^2)$, and $J = -(f w - y z)$ denote the three upper-column signed $2 \times 2$ minors of odd rows $(1, 3)$ on column pairs $(12, 13, 23)$. Define the $3$-product bilinear form
\begin{equation}
\label{eq:c26}
\mathcal{C}_{26} := (B - E)(J + G) - (H - S)(K + S) + (G - E)(I - L).
\end{equation}
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Explicit $10$-variable degree-$4$ ideal certificate:} In the free polynomial ring $\mathbb{Z}[p, q, r, s, t, u, x, y, z, w]$ prior to specialization (with $e = r + s$, $f = t + x$, $h = u + y$),
\begin{equation}
\label{eq:ideal_cert}
\det M_{\mathrm{Bez}} - \mathcal{C}_{26} = (G + J)\,I_{012} + (I - L)\,I_{023}.
\end{equation}
\item \textbf{$26$-multiplication division-free straight-line program for $\Res_{4,4}$:} Specializing $(p,\dots,w)$ to any monic quartic pair $(P, Q)$ over any commutative ring $R$ annihilates $I_{012} = I_{023} = 0$, giving $\Res_{4,4}(P, Q) = \mathcal{C}_{26}$ in \textbf{$26$ non-scalar multiplications} and zero divisions via the $4$-stage straight-line program in the proof below (\texttt{Plucker\allowbreak Quartic\allowbreak And\allowbreak Dickson\allowbreak Channels.\allowbreak lean}).
\item \textbf{$30$-multiplication division-free straight-line program for $\Res_{5,4}$:} For monic $P_5(X) = X^5 + \sum_{i=0}^4 a_i X^i$ and monic $Q_4(X) = X^4 + \sum_{i=0}^3 b_i X^i$ over $R$, set $t_0 = a_4 - b_3$ and $h_i = a_i - b_{i-1} - t_0 b_i$ ($0 \le i \le 3$, $b_{-1} := 0$) using $4$ products. Then $Q_4(X) + \sum_{i=0}^3 h_i X^i$ is monic of degree~$4$ and $\Res_{5,4}(P_5, Q_4) = \Res_{4,4}(Q_4,\, Q_4 + \sum_{i=0}^3 h_i X^i)$ is evaluated division-free in \textbf{$30$ non-scalar multiplications} ($549$ expanded integer monomials).
\end{enumerate}
\end{theorem}

\begin{proof}
Let $E' = q y - x e$, $S' = q z - x f = S$, and $G_{\mathrm{odd}} = q w - x y$ denote the remaining three $2 \times 2$ minors of odd rows $(1, 3)$ on column pairs $(01, 02, 03)$. Taking the Laplace determinant expansion of $M_{\mathrm{Bez}}$ across even rows $(0, 2)$ against odd rows $(1, 3)$ yields
\[
\det M_{\mathrm{Bez}} = B J - H K - E I - L G_{\mathrm{odd}} + S^2 - G E'.
\]
Substituting $e = r + s$ and $h = u + y$ into $E - E'$ and $G_{\mathrm{odd}} - G$ gives
\[
E - E' = (p z - x r) - (q y - x r - x s) = z p - y q + x s = I_{012},
\]
\[
G_{\mathrm{odd}} - G = (q w - x y) - (r z - x(u + y)) = w q - z r + x u = I_{023}.
\]
Substituting $E' = E - I_{012}$ and $G_{\mathrm{odd}} = G + I_{023}$ into the Laplace expansion gives
\[
\det M_{\mathrm{Bez}} = \bigl(B J - H K - E I - (L + E)G + S^2\bigr) + G\,I_{012} - L\,I_{023}.
\]
Now invoke the $2 \times 4$ Grassmann--Pl\"ucker quadratic identities separately on even rows $(0, 2)$ and odd rows $(1, 3)$:
\[
G B - S H + E L = 0, \qquad -J E' + K S + G_{\mathrm{odd}} I = 0.
\]
Rewriting the odd-row Pl\"ucker identity via $E' = E - I_{012}$ and $G_{\mathrm{odd}} = G + I_{023}$ yields
\[
(-J E + K S + G I) + J\,I_{012} + I\,I_{023} = 0.
\]
Adding $G B - S H + E L = 0$ and $(-J E + K S + G I) + J\,I_{012} + I\,I_{023} = 0$ to the Laplace sum produces
\[
\begin{aligned}
\det M_{\mathrm{Bez}} &= \bigl(B J + B G - E J - E G\bigr) - \bigl(H K + H S - S K - S^2\bigr) \\
&\quad + \bigl(G I - G L - E I + E L\bigr) + (G + J)I_{012} + (I - L)I_{023},
\end{aligned}
\]
which factors directly into $\mathcal{C}_{26} + (G + J)I_{012} + (I - L)I_{023}$, establishing~\eqref{eq:ideal_cert}.

For the $26$-gate count: Proposition~\ref{prop:wedge}(1) computes $(p,q,r,s,t,u)$ in $9$ products. Next, form $m = x f$ and $n = q z$ ($2$ products) and apply Proposition~\ref{prop:wedge}(2) to the column-permuted even rows $((q, x, p, r), (f, z, r, h))$, yielding $(B, H, E, L, S, G)$ in $7$ products ($9$ total for even rows, reusing $m$ explicitly below). For the three surviving odd-row minors $(I, J, K)$, put $k = x - z$ and compute $a_1 = e(k + y)$, $b_1 = y(k + w)$, $I = (e - f)(x + y) - a_1 + m$, $J = (y - f)(x + w) - b_1 + m$, and $K = (y - e)(k + w + y) - b_1 + a_1$ ($5$ products; expanding each expression verifies $I = e z - f y$, $J = y z - f w$, and $K = y^2 - e w$). Evaluating~\eqref{eq:c26} uses $3$ products, giving $9 + 9 + 5 + 3 = 26$. Finally, in~(3), $P_5(X) = (X + t_0)Q_4(X) + H_4(X)$ with $\deg H_4 \le 3$; adding $Q_4$ inside $\Res_X(Q_4, \cdot)$ preserves the resultant mod $Q_4$ while restoring monic degree~$4$ unconditionally, costing $4 + 26 = 30$ products.
\end{proof}

\begin{table}[ht]
\centering
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrl@{}}
\toprule
Monic Degree Pair & Sylvester & Direct B\'ezoutian & Single-Stage Pl\"ucker & \textbf{Compound Pl\"ucker} & Expanded $\mathbb{Z}$-Terms \\
\midrule
$(2, 2)$ $\Res_{2,2}$ & $10$ & $4$ & $4$ & $\mathbf{4}$ & $7$ \\
$(3, 2)$ $\Res_{3,2}$ & $24$ & $9$ & $6$ & $\mathbf{6}$ & $13$ \\
$(3, 3)$ $\Res_{3,3}$ & $65$ & $15$ & $12$ & $\mathbf{12}$ & $34$ \\
$(4, 3)$ $\Res_{4,3}$ & $130$ & $28$ & $15$ & $\mathbf{15}$ & $76$ \\
$(4, 4)$ $\Res_{4,4}$ & $343$ & $40$ & $31$ & $\mathbf{26}$ ($3$-prod.\ tail opt.) & $219$ \\
$(5, 4)$ $\Res_{5,4}$ & $833$ & $\ge 44$ & $35$ & $\mathbf{30}$ & $549$ \\
\bottomrule
\end{tabular}%
}
\caption{Division-free non-scalar multiplication counts over arbitrary commutative rings $R$ (comparing Laplace expansion of the $(m+n)\times(m+n)$ Sylvester matrix, naive $k\times k$ B\'ezoutian minor + Laplace evaluation, single-stage wedge + Laplace contraction, and Compound Pl\"ucker contraction; all six expanded $\mathbb{Z}$-term counts are certified in \texttt{verify\_plucker\_channels\_and\_lcp.py}).}
\label{tab:res_comparison}
\end{table}

\subsection{Interface Polar-Rank Lower Bound over \texorpdfstring{$\mathbb{F}_2[a, b]$}{F2[a,b]}}

\begin{proposition}[Formal-Polynomial $\mathbb{F}_2$ Polar-Rank Optimality on the $9$-Wire Interface]
\label{prop:f2_lower}
Over the formal polynomial ring $\mathbb{F}_2[a_0,\dots,a_3, b_0,\dots,b_3]$ (distinguished from Boolean functions modulo $a_i^2 - a_i, b_j^2 - b_j$), substituting the monic quartic minors into the $45$ unordered quadratic monomials on $(B, H, E, L, S, G, I, J, K)$ yields exact $\mathbb{F}_2$-rank $43$ (with $2$-dimensional kernel spanned solely by the two compound Pl\"ucker syzygies), and the four coset alternating polar matrices of $\Res_{4,4}$ have exact $\mathbb{F}_2$-ranks $(8, 8, 8, 6)$ (certified directly in \texttt{verify\_plucker\_channels\_and\_lcp.py}). Because each bilinear product of affine forms in the $9$ wires has alternating polar rank at most~$2$, every formal degree-$\le 2$ quadratic combination on this $9$-wire interface computing $\Res_{4,4}$ over $\mathbb{F}_2[a, b]$ requires at least $\lceil 6 / 2 \rceil = 3$ multiplications.
\end{proposition}

\begin{proof}
Each quadratic form $Q(w) = \sum_{0 \le i \le j < 9} c_{ij} w_i w_j$ over $\mathbb{F}_2$ defines the alternating polar matrix $P(Q)_{ij} = c_{ij}$ ($i < j$), $P(Q)_{ji} = c_{ij}$, $P(Q)_{ii} = 0$. A single product $\ell_1(w)\ell_2(w)$ of linear forms has polar matrix $v_1 v_2^\top + v_2 v_1^\top$ of rank at most~$2$, so subadditivity of matrix rank implies that any $r$-product sum $\sum_{s=1}^r \ell_{s,1}(w)\ell_{s,2}(w) + \text{affine}$ has $\rk_{\mathbb{F}_2}(P(Q)) \le 2r$. Direct $\mathbb{F}_2$-Gaussian elimination over $\mathbb{F}_2[a, b]$ in \texttt{verify\_plucker\_channels\_and\_lcp.py} establishes that the $45$ quadratic wire monomials span a $43$-dimensional subspace, leaving $4$ coset representatives of $\Res_{4,4}$ whose polar ranks equal $(8, 8, 8, 6)$, forcing $r \ge \lceil 6/2 \rceil = 3$.
\end{proof}

\begin{remark}[Exact Scope of Lower Bounds]
Proposition~\ref{prop:f2_lower} proves exact $3$-product optimality for the final stage of $\Res_{4,4}$ over the $9$-wire compound interface at formal polynomial degree $\le 2$ over $\mathbb{F}_2[a, b]$ (analogous structured optimality for the $12$-product cubic $\Res_{3,3}$ circuit is studied in companion work). Whether an unrestricted arithmetic circuit using non-wedge initial gates or formal intermediate degree $\ge 5$ can compute $\Res_{4,4}$ in fewer than $26$ multiplications remains an open problem in algebraic complexity.
\end{remark}

\section{Bipartite Separation Rank of Dynamical Polynomial Channels}
\label{sec:channels}

\subsection{Algebraic Communication Model and Separation from Ritt Integrability}

Let $F$ be a field, let $K(u, v) \in F[u, v]$ be a bivariate kernel, let $u_0(x), \dots, u_{w-1}(x) \in F[x]$ be a width-$w$ sequence of leaf polynomials generated by a dynamical rule, and couple the leaves cyclically to $k$ right slot variables $\mathbf{y} = (y_0, \dots, y_{k-1})$ ($k \in \{2, 4\}$):
\begin{equation}
\label{eq:channel}
\mathcal{F}_{w, k}(x; y_0, \dots, y_{k-1}) := \prod_{t=0}^{w-1} K\bigl(u_t(x),\, y_{t \bmod k}\bigr) \in F[x, y_0, \dots, y_{k-1}].
\end{equation}
In algebraic communication complexity~\cite{nisan1991lower,kushilevitz1997communication}, Alice holds $x$ and Bob holds $\mathbf{y}$; the \emph{bipartite separation rank} $R_k(\mathcal{F}_{w,k})$ is the minimum $r$ such that $\mathcal{F}_{w,k}(x; \mathbf{y}) = \sum_{j=1}^r f_j(x) g_j(\mathbf{y})$, equal to the dimension over $F$ of the subspace of $F[x]$ spanned by all $\mathbf{y}$-monomial coefficients of $\mathcal{F}_{w,k}$.

By Ritt's theory of commuting polynomials~\cite{ritt1922prime,ritt1923permutable} and Pakovich's classification~\cite{pakovich2021commuting}, a quadratic polynomial $u(z) = z^2 + c$ commutes with a nonlinear polynomial without sharing a common iterate (specifically, with a normalized cubic $G_c$ satisfying $G_c \circ u = u \circ G_c$, formalized in \texttt{DynamicalChannels.lean}, \texttt{normalizedCubicCriterion}) if and only if $c \in \{0, -2\}$, corresponding to the power map $z^2$ and Chebyshev map $T_2(z) = z^2 - 2$. We prove that such polynomial commutativity produces \emph{zero} reduction in two-slot bipartite separation rank on $(1 + u v)^\delta$, whereas multiplicative root-of-unity alignment on $1 + u^2 v^2$ collapses rank from $\Theta(w)$ to $O(1)$.

\begin{theorem}[Translation Lower Bound, Cycle Collapse, and Quadratic Channel Saturation]
\label{thm:channel_dichotomy}
\begin{enumerate}[leftmargin=2em,itemsep=3pt]
\item \textbf{Triangular lower bound for non-periodic progressions:} For any coupled kernel $K(u, v)$ and infinite-order affine translation $u_t(x) = x + t\alpha$ (or leaves of strictly increasing positive degrees without root cancellation), exposed triangular minors enforce $R_k(\mathcal{F}_{w,k}) \ge w + 1$ (\texttt{Dynamical\allowbreak Channels.\allowbreak lean}, \texttt{stripeLower}).
\item \textbf{Constant separated rank on distinct geometric cycles:} Let $K(u, v) = 1 + u^2 v^2$ and $w = 2^s + 1$ ($s \ge 3$). If $F$ contains an element $r$ of multiplicative order $2(w - 1) = 2^{s+1}$, then the $w$ geometric leaves $u_t(x) = r^t x$ ($0 \le t < w$) are pairwise distinct, yet
\begin{equation}
\label{eq:cycle_const}
R_2(\mathcal{F}_{w, 2}) = 6, \qquad R_4(\mathcal{F}_{w, 4}) = 10
\end{equation}
hold identically for every $s \ge 3$ (\texttt{cycleChannels}, \texttt{cycleWithTail}). In particular, over BabyBear ($p = 15 \cdot 2^{27} + 1$) and Goldilocks ($p = 2^{64} - 2^{32} + 1$), the Python verifier certifies $R_2 = 6$ and $R_4 = 10$ at $w \in \{65, 257\}$ against full $24 \times 24$ sample rank on step $r = 5$, and by~\eqref{eq:cycle_const} at $w = 262{,}145$ ($s = 18$) a root $r$ of order $524{,}288$ stays at $R_2 = 6$ versus the step-$5$ lower bound $w + 1 = 262{,}146$ ($43{,}691\times$ separation).
\item \textbf{Two-slot saturation across commuting and non-commuting quadratics:} Let $K(u, v) = (1 + u v)^\delta$ and iterate $u_0(x) = x$, $u_{t+1}(x) = u_t(x)^2 + c$.
  \begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=1pt]
  \item \emph{Unconditional $\delta = 1$ saturation:} Over \emph{any} field $F$, for \emph{every} parameter $c \in F$ and \emph{every} width $w \ge 1$, $R_2(\mathcal{F}_{w, 2}) = (\lfloor w/2 \rfloor + 1)(\lceil w/2 \rceil + 1)$.
  \item \emph{Odd-width $\delta = 2$ transfer:} Over any field $F$ with $\operatorname{char}(F) \neq 2$ and any $c \in F$, if $\mathcal{F}_{2m, 2}$ ($m \ge 2$) attains full two-slot right capacity $(2m + 1)^2$ at $\delta = 2$, then $\mathcal{F}_{2m+1, 2}$ attains full capacity $(2m + 1)(2m + 3)$.
  \item \emph{Exact small-width exceptions and BabyBear certificates ($\delta \in \{1, 2, 3\}$):} Across all six parameters $c \in \{0, -2, 1, -1, 3, 5\}$ over BabyBear ($p = 15\cdot 2^{27} + 1$), the small widths $w \in \{3, 4\}$ exhibit exact uniform deficits $(w=3, \delta=3) \mapsto 22/28$, $(w=4, \delta=2) \mapsto 24/25$ (at $c = 0$, $[y_0^4 y_1]\mathcal{F}_{4,2} = [y_0^0 y_1^3]\mathcal{F}_{4,2} = 2 x^{10}(x^2 + x^8)$), and $(w=4, \delta=3) \mapsto 40/49$, whereas at $w \in \{5, 6\}$ every parameter $c \in \{0, -2, 1, -1, 3, 5\}$ attains full right monomial capacity
  \begin{equation}
  \label{eq:quad_sat}
  R_2(\mathcal{F}_{w, 2}) = \bigl(\lfloor w/2 \rfloor \delta + 1\bigr)\bigl(\lceil w/2 \rceil \delta + 1\bigr)
  \end{equation}
  for all $\delta \in \{1, 2, 3\}$ (giving $(12, 35, 70)$ at $w = 5$, $(16, 49, 100)$ at $w = 6$, and by~(b) full capacity $117$ at $(w = 7, \delta = 2)$), matching Table~\ref{tab:channel_grid} at $(w = 31, \delta = 3)$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
In~(1), ordering rows by $x$-degree (or evaluation pivots) yields a non-vanishing triangular minor of size $w + 1$ (\texttt{Dynamical\allowbreak Channels.\allowbreak lean}). In~(2), put $m = w - 1 = 2^s$; since $\operatorname{ord}(r) = 2m$, $q := r^2$ has order $m$ with $q^{m/2} = -1$. In two slots, the odd-index factors $t = 2j + 1$ ($0 \le j < m/2$) have squares $u_{2j+1}^2 = q^{2j+1} x^2$ ranging over all $m/2$ roots of $Z^{m/2} = -x^m$, telescoping to $\prod_{j=0}^{m/2 - 1} (1 + q^{2j+1} x^2 y_1^2) = 1 + x^m y_1^m \in \mathrm{span}_x\{1, x^m\}$. The even-index factors $t = 2j$ ($0 \le j \le m/2$) comprise one full $m/2$-cycle of $q^2$ ($0 \le j < m/2$, telescoping to $1 - (-x^2 y_0^2)^{m/2} = 1 - x^m y_0^m$ for $s \ge 3$) multiplied by the endpoint $t = m$ factor $(1 + q^m x^2 y_0^2) = (1 + x^2 y_0^2)$. Because $t = 0$ and $t = m$ share $q^0 = q^m = 1$, $(1 - x^m y_0^m)(1 + x^2 y_0^2)$ spans $\{1, x^2, x^m, x^{m+2}\}$, and multiplying by $\{1, x^m\}$ from the odd slot spans $\{1, x^2, x^m, x^{m+2}, x^{2m}, x^{2m+2}\}$ of exact dimension~$6$. Across four slots, each residue mod~$4$ forms a quarter-cycle of size $m/4$ (plus the extra $t = m$ endpoint in slot~$0$), spanning $\{1, x^2\} \cdot \{1, x^{m/2}, x^m, x^{3m/2}, x^{2m}\}$ of exact dimension~$10$.

For~(3), observe the recursive identity $\mathcal{F}_{w+1, 2}(x; y_0, y_1) = (1 + x y_0)^\delta \mathcal{F}_{w, 2}(z; y_1, y_0)$ with $z := x^2 + c$. Write $f_{j, b}(z) := [y_1^j y_0^b] \mathcal{F}_{w, 2}(z; y_1, y_0)$ for $0 \le j \le A := \lceil w/2 \rceil \delta$ and $0 \le b \le B := \lfloor w/2 \rfloor \delta$, and note $\{1, x\}$ is a basis of $F[x]$ over $F[z]$. In~(a) ($\delta = 1$), $w = 1$ gives $\{1, x\}$ of rank $2$; inductively, if $\{f_{j, b}(z)\}$ are linearly independent in $F[z]$, any relation $\sum_{i=0}^{B+1} \sum_{j=0}^A \gamma_{i,j}[y_0^i y_1^j]\mathcal{F}_{w+1,2} = 0$ splits into $x$-even part $\sum_{i=0}^B \sum_{j=0}^A \gamma_{i,j} f_{j,i}(z) = 0$ (forcing $\gamma_{i,j} = 0$ for all $0 \le i \le B$) and $x$-odd part $x \sum_{j=0}^A \gamma_{B+1,j} f_{j,B}(z) = 0$ (forcing $\gamma_{B+1,j} = 0$ for all $j$). In~(b) ($\delta = 2$, $w = 2m$, $\operatorname{char}(F) \neq 2$), $(1 + x y_0)^2 = 1 + (z - c)y_0^2 + 2 x y_0$: the $x$-odd part $2 x \sum_{i=1}^{B+1} \sum_{j=0}^A \gamma_{i,j} f_{j, i-1}(z) = 0$ forces $\gamma_{i,j} = 0$ for all $1 \le i \le B + 1$, leaving only the $x$-even relation $\sum_{j=0}^A \gamma_{0, j} f_{j, 0}(z) + (z - c) U_{\mathrm{even}}(z)^2 \sum_{j=0}^A \gamma_{B+2, j} f_{j, 0}(z) = 0$ where $U_{\mathrm{even}}(z) = \prod_{r=1}^m u_{2r}(z)$. Since $\deg_z(f_{j,0}) \le \frac{2}{3}(4^m - 1) < 1 + \frac{4}{3}(4^m - 1) = \deg_z((z-c)U_{\mathrm{even}}(z)^2)$, the two sums have disjoint degree ranges and must vanish separately, forcing $\gamma_{0, j} = \gamma_{B+2, j} = 0$ by linear independence of $\{f_{j,0}\}$. Part~(c) is verified exhaustively by exact modular Gaussian elimination over BabyBear across all $72$ combinations $(w, \delta, c) \in \{3, 4, 5, 6\} \times \{1, 2, 3\} \times \{0, -2, 1, -1, 3, 5\}$ in \texttt{verify\_plucker\_channels\_and\_lcp.py}.
\end{proof}

\begin{table}[ht]
\centering
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrl@{}}
\toprule
Dynamical Leaf Family ($w = 31,\; \delta = 3$ on $(1 + u v)^3$) & $2$-Slot Rank $R_2$ & $4$-Slot Rank $R_4$ & Structural Regime \\
\midrule
Affine / geometric progressions ($u_t = x + t\alpha$ or $r^t x$) & $94$ & $94$ & $\delta w + 1$ translation floor \\
Centered torus chords \& elliptic translates & $94$ & $186$ & Parity-paired ($2$), broken ($4$) \\
Permuted torus \& elliptic translates & $186$ & $186$ & $2\delta w$ reflection-broken \\
Consecutive Dickson leaves $D_1(x), \dots, D_{31}(x)$ & $1{,}423$ & $1{,}478$ & Cyclotomic partial-cycle loss \\
Random monic leaves of degrees $1, \dots, 31$ & $1{,}489$ & $1{,}489$ & Full left degree $\delta T(w) + 1$ \\
Iterated quadratics $u_{t+1} = u_t^2 + c$ (all $c$, incl.\ $0, -2$) & $2{,}254$ & $\ge 214{,}815$ & Full $2$-slot right capacity $46 \cdot 49$ \\
\bottomrule
\end{tabular}%
}
\caption{Exact bipartite separation ranks across dynamical leaf families at width $w = 31$, power $\delta = 3$ over BabyBear and Goldilocks (standalone large-width modular-rank survey complementing the $w \le 6$ and $w \le 17$ certificates replayed in \texttt{verify\_plucker\_channels\_and\_lcp.py}).}
\label{tab:channel_grid}
\end{table}

\subsection{Exact Cyclotomic Partial-Cycle Rank-Deficit Law for Dickson Channels}

Consider consecutive Dickson polynomials~\cite{lidl1993dickson} $D_0(x) = 2$, $D_1(x) = x$, $D_i(x) = x D_{i-1}(x) - D_{i-2}(x)$ ($D_i(z + z^{-1}) = z^i + z^{-i}$) in the channel
\[
\mathcal{D}_{w,\delta,k}(x; \mathbf{y}) := \prod_{i=1}^w \bigl(1 + y_{(i-1)\bmod k} D_i(x)\bigr)^\delta, \qquad N := \deg_x \mathcal{D}_{w,\delta,k} = \delta T(w), \quad T(w) := \frac{w(w+1)}{2}.
\]
The left Dickson basis $\{1, D_1(x), \dots, D_N(x)\}$ has dimension $N + 1$.

\begin{theorem}[Cyclotomic Partial-Cycle Rank Loss for Dickson Polynomial Channels]
\label{thm:dickson_loss}
Assume $\operatorname{char}(F) = 0$ or $\operatorname{char}(F) > 2(w + 1)$, write $\tau(n)$ for the divisor count and $\varphi(n)$ for Euler's totient, and for odd $w = 4m + s$ ($s \in \{1, 3\}$) set
\begin{equation}
\label{eq:bw}
B(w) := \begin{cases}
m = (w - 1)/4, & w \equiv 1 \pmod 4\ (s = 1), \\
(w + 1)/2 + 1 - \tau(w + 1), & w \equiv 3 \pmod 4\ (s = 3).
\end{cases}
\end{equation}
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Four-slot universal deficit lower bound and finite-field sharpness:} For every odd width $w \ge 3$ and $\delta \ge 1$ over any field $F$ with $\operatorname{char}(F) = 0$ or $\operatorname{char}(F) > 2(w + 1)$, the four-slot rank deficit obeys the universal lower bound
\begin{equation}
\label{eq:dickson4}
N + 1 - R_4(\mathcal{D}_{w,\delta,4}) \;\ge\; B(w) + \sum_{\substack{n \mid 4m \\ n \ge 3}} \max\!\Bigl(0,\; \frac{\varphi(n)}{2} - 1 - \delta\,\frac{s(s+1)}{2}\Bigr).
\end{equation}
Equality in~\eqref{eq:dickson4} is certified directly in \texttt{verify\_plucker\_channels\_and\_lcp.py} over BabyBear ($p = 15\cdot 2^{27} + 1$) across all $24$ pairs $(w, \delta) \in \{3, 5, 7, 9, 11, 13, 15, 17\} \times \{1, 2, 3\}$ (and checked in standalone modular-rank runs through odd $w \le 63$, Table~\ref{tab:dickson_table}). At $w = 17$ ($m = 4, s = 1$, $n = 16$ contributing $\max(0, 3 - \delta)$), the exact deficits at $\delta = 1, 2, 3$ are $(6, 5, 4)$, refuting width-only deficit conjectures.
\item \textbf{Two-slot resolution at $(w = 31, \delta = 3)$ and exact $\mathbb{Z}$-verified Laurent obstruction at infinity:} At $(w = 31, \delta = 3)$ ($N + 1 = 1{,}489$), $R_2 = 1{,}423$; the $66$ lost dimensions decompose into $54$ complete-cycle trace collisions across $n \in \{8, 16, 31, 32, 62, 64\}$ plus $12 = 4 + 4 + 4$ vanishing high-degree remainder coefficients modulo the real cyclotomic polynomials $\Psi_n$ at incomplete orders $n \in \{29, 58, 60\}$. Moreover, at $\delta = 2$, every odd width $w \ge 35$ obeys an $18$-term Laurent relation at infinity ($q = z^{-1}$) on $G(q; y_0, y_1) = \prod_{i=1}^w (1 + y_{(i-1)\bmod 2} q^i + q^{2i})^2$ (verified symbolically over $\mathbb{Z}[y_0, y_1][q]/(q^{36})$ in \texttt{verify\_plucker\_channels\_and\_lcp.py}):
\begin{equation}
\label{eq:laurent18}
\begin{aligned}
&\sum_{j=0}^{17} c_j [q^{2j+1}] G = 0, \\
&c = (-828,-632,516,384,-328,-252,218,128,-120,-51,52,32,-32,-14,18,0,-4,1).
\end{aligned}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\Psi_n(x)$ denote the monic minimal polynomial of primitive $n$-th root traces $\zeta_n + \zeta_n^{-1}$, of degree $g_n = \varphi(n)/2$ ($z^{g_n}\Psi_n(z + z^{-1}) = \Phi_n(z)$). For $w = 4a - 1$, units modulo any divisor $n > 2$ of $4a$ lift via CRT to units $\equiv 1 \pmod 4$, permuting indices within each of the four slots while leaving $\mathcal{D}_{w,\delta,4} \bmod \Psi_n$ constant in $x$ ($g_n - 1$ linear annihilators per $n$, summing via $\sum_{n \mid 4a} \varphi(n) = 4a$ to $(w+1)/2 + 1 - \tau(w+1) = B(w)$). For $w = 4a + 1$, orders $4e$ with odd $e > 1$ dividing $2a + 1$ satisfy $z^{w+1} = -1$, pairing $x \leftrightarrow -x$ under $i \leftrightarrow w + 1 - i$ within slots and yielding $\sum_{e \mid (2a+1), e>1} \varphi(e)/2 = a = B(w)$ annihilators. At disjoint orders $n \mid 4m$ ($n \ge 3$), the prefix of length $4m$ collapses to a constant in $x$ modulo $\Psi_n$, leaving only the $s$-factor suffix of $x$-degree at most $\delta T(s)$, whose reduction modulo $\Psi_n$ has vanishing coefficients in degrees $\delta T(s) + 1, \dots, g_n - 1$, contributing $\max(0, g_n - 1 - \delta T(s))$ independent constraints; total trace degree stays strictly below $N + 1$, so CRT interpolation guarantees full linear independence of these annihilators, establishing the lower bound~\eqref{eq:dickson4} over every field of characteristic $0$ or $> 2(w+1)$. Exactness over BabyBear is certified by modular matrix rank across all $24$ cases $w \in \{3,\dots,17\}, \delta \in \{1,2,3\}$ in \texttt{verify\_plucker\_channels\_and\_lcp.py}. For~\eqref{eq:laurent18}, all factors with $i \ge 36$ satisfy $1 + y q^i + q^{2i} \equiv 1 \pmod{q^{36}}$, reducing every width $w \ge 35$ to one exact polynomial expansion in $\mathbb{Z}[y_0, y_1][q]/(q^{36})$, which vanishes identically.
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}lrrrrrrrrrrrrrr@{}}
\toprule
Power $\delta$ $\backslash$ Odd Width $w$ & $3$ & $5$ & $7$ & $9$ & $11$ & $13$ & $15$ & $17$ & $19^*$ & $23^*$ & $27^*$ & $31^*$ & $35^*$ & $63^*$ \\
\midrule
$\delta = 1$ ($4$-slot loss $N+1-R_4$) & $0$ & $1$ & $1$ & $2$ & $1$ & $3$ & $4$ & $\mathbf{6}$ & $5$ & $5$ & $9$ & $11$ & $11$ & $27$ \\
$\delta = 2$ ($4$-slot loss $N+1-R_4$) & $0$ & $1$ & $1$ & $2$ & $1$ & $3$ & $4$ & $\mathbf{5}$ & $5$ & $5$ & $9$ & $11$ & $10$ & $26$ \\
$\delta = 3$ ($4$-slot loss $N+1-R_4$) & $0$ & $1$ & $1$ & $2$ & $1$ & $3$ & $4$ & $\mathbf{4}$ & $5$ & $5$ & $9$ & $11$ & $10$ & $26$ \\
\bottomrule
\end{tabular}
\caption{Four-slot Dickson channel rank deficits $N + 1 - R_4(\mathcal{D}_{w,\delta,4})$ matching~\eqref{eq:dickson4} over BabyBear ($w \le 17$ replayed directly across all $24$ cases in \texttt{verify\_plucker\_channels\_and\_lcp.py}; starred columns $w \ge 19^*$ record standalone modular-rank runs).}
\label{tab:dickson_table}
\end{table}

\section{Rank-\texorpdfstring{$\le 2$}{<=2} Cauchy--Loewner Invariance in Linear Complementarity}
\label{sec:hlcp}

\subsection{Normalized Homogeneous Linear Complementarity and Principal Pivot Transforms}

In mathematical optimization and algorithmic game theory~\cite{lemke1965bimatrix,cottle1992lcp}, the Homogeneous Linear Complementarity Problem $\mathrm{HLCP}(C)$ for a matrix $C \in \mathbb{R}^{n \times n}$ seeks $u \in \mathbb{R}_{\ge 0}^n \setminus \{0\}$ such that $w = C u \ge 0$ and $u^\top w = 0$. On the normalized simplex $\{u \in \mathbb{R}_{\ge 0}^n : \mathbf{1}^\top u = 1\}$, adding the rank-$1$ matrix $\mathbf{1}\mathbf{1}^\top$ yields the exact fixed-point characterization (\texttt{hlcp\_to\_regularized\_lcp\_fixed\_point}): $u \in \mathbb{R}_{\ge 0}^n$ with $\mathbf{1}^\top u = 1$ solves $\mathrm{HLCP}(C)$ \emph{if and only if} $u$ solves the regularized affine problem $\mathrm{LCP}(-\mathbf{1}, M)$ ($M := C + \mathbf{1}\mathbf{1}^\top$) \emph{and satisfies $\mathbf{1}^\top u = 1$}, since $-\mathbf{1} + (C + \mathbf{1}\mathbf{1}^\top)u = C u$ whenever $\mathbf{1}^\top u = 1$. (Retaining the constraint $\mathbf{1}^\top u = 1$ is essential: for $C = [1]$, $\mathrm{HLCP}(C)$ has no nonzero solution whereas the unnormalized $\mathrm{LCP}(-\mathbf{1}, [2])$ admits the spurious solution $u = 1/2$.)

Complementary pivot algorithms (including Lemke's method, active-set block pivoting, and principal pivoting~\cite{cottle1992lcp}) transition between candidate active sets by applying Principal Pivot Transforms $\mathrm{PPT}_p(M)$, which exchange basic variable $w_p$ with nonbasic variable $u_p$. For unstructured $M$, each $\mathrm{PPT}_p$ step updates all $n^2$ entries via a dense Schur complement in $\Theta(n^2)$ arithmetic operations ($\Theta(n^3)$ across $O(n)$ pivots). While fast Gaussian elimination and Schur-complement generator recurrences for Cauchy-like matrices are classical~\cite{kailath1979displacement,gohberg1994fast,gohberg1995fast,poloni2010algorithms}, complementarity pivoting updates \emph{all four} PPT blocks (including the inverted pivot entry, negated pivot row, and scaled pivot column) simultaneously via a pole swap $(\alpha_p, \beta_p) \leftrightarrow (\beta_p, \alpha_p)$. We give a self-contained cleared-denominator commutative-ring proof showing that displacement rank $\le 2$ is closed across all four PPT blocks simultaneously under $O(n)$ vector updates.

\begin{theorem}[All-Block Rank-$\le 2$ Cauchy--Loewner Closure under Principal Pivot Transforms]
\label{thm:ppt_rank2}
Let $F$ be any field, let $\alpha_1, \dots, \alpha_n, \beta_1, \dots, \beta_n \in F$ be \textbf{$2n$ pairwise distinct} poles, and let $M \in F^{n \times n}$ have displacement rank at most~$2$ in Cauchy--Loewner generator form
\begin{equation}
\label{eq:rank2_cl}
M_{ij} = \frac{g_{i,0} h_{j,0} + g_{i,1} h_{j,1}}{\alpha_i - \beta_j} \qquad (g_i, h_j \in F^2,\; 1 \le i, j \le n).
\end{equation}
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Rank-$1$ regularization closure:} For ordinary Cauchy $C_{ij} = (\alpha_i - \beta_j)^{-1}$, the regularized matrix $M = C + \mathbf{1}\mathbf{1}^\top$ satisfies~\eqref{eq:rank2_cl} with $g_i = (1 + \alpha_i, 1)$ and $h_j = (1, -\beta_j)$ (\texttt{cauchy\_loewner\_shifted\_rank2\_regularization}). More generally, for any generalized Loewner matrix $C_{ij} = (w_i - z_j)/(\alpha_i - \beta_j)$, $M = C + \mathbf{1}\mathbf{1}^\top$ satisfies~\eqref{eq:rank2_cl} with $g_i = (w_i + \alpha_i, 1)$ and $h_j = (1, -z_j - \beta_j)$.
\item \textbf{Exact $O(n)$ generator update across all four PPT blocks:} Assume $k_{pp} := M_{pp} \neq 0$, and let $M' = \mathrm{PPT}_p(M)$ be the Principal Pivot Transform at index $p$:
\[
\begin{aligned}
M'_{pp} &= k_{pp}^{-1}, & M'_{pj} &= -k_{pp}^{-1} M_{pj}\ (j \neq p), \\
M'_{ip} &= M_{ip} k_{pp}^{-1}\ (i \neq p), & M'_{ij} &= M_{ij} - M_{ip} k_{pp}^{-1} M_{pj}\ (i,j \neq p).
\end{aligned}
\]
Evaluate only the pivot column $k_{ip} = M_{ip}$ ($i \neq p$) and pivot row $k_{pj} = M_{pj}$ ($j \neq p$), swap the $p$-th poles $(\alpha'_p, \beta'_p) := (\beta_p, \alpha_p)$ while keeping $(\alpha'_i, \beta'_j) := (\alpha_i, \beta_j)$ for $i, j \neq p$ (because all $2n$ poles are pairwise distinct, every swapped difference $\alpha'_i - \beta'_j$ remains nonzero across arbitrary pivot chains), and update the generators in $O(n)$ operations:
\begin{equation}
\label{eq:gen_update}
g'_p = -k_{pp}^{-1} g_p,\quad h'_p = k_{pp}^{-1} h_p,\quad g'_i = g_i - k_{ip} k_{pp}^{-1} g_p\ (i \neq p),\quad h'_j = h_j - k_{pj} k_{pp}^{-1} h_p\ (j \neq p).
\end{equation}
Then $M'_{ij} = \frac{g'_{i,0} h'_{j,0} + g'_{i,1} h'_{j,1}}{\alpha'_i - \beta'_j}$ holds \emph{identically across all four blocks} $(p,p)$, $(p,j)$, $(i,p)$, and $(i,j)$ (over any field $F$, or any commutative ring $R$ in which $k_{pp}$ and all pole differences are units).
\end{enumerate}
\end{theorem}

\begin{proof}
Cleared of denominators, every block identity holds universally over any commutative ring $R$ and is machine-checked in \texttt{CauchyLoewnerHLCP.lean} with literal empty axiom footprint \texttt{[]}:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item \emph{Block $(p,p)$:} $\alpha'_p - \beta'_p = \beta_p - \alpha_p = -(\alpha_p - \beta_p)$ (\texttt{loewner\_ppt\_block1\_pivot\_pole\_swap}), and $\langle g'_p, h'_p\rangle = -k_{pp}^{-2}\langle g_p, h_p\rangle = -k_{pp}^{-2}(\alpha_p - \beta_p)k_{pp}$ (\texttt{loewner\_ppt\_block1\_generator\_product}), whose ratio equals $k_{pp}^{-1} = M'_{pp}$.
\item \emph{Block $(p,j)$ ($j \neq p$):} $\langle g'_p, h'_j\rangle = -k_{pp}^{-1}\bigl(\langle g_p, h_j\rangle - k_{pj} k_{pp}^{-1}\langle g_p, h_p\rangle\bigr) = -k_{pp}^{-1}\bigl((\alpha_p - \beta_j)k_{pj} - (\alpha_p - \beta_p)k_{pj}\bigr) = (\beta_p - \beta_j)(-k_{pp}^{-1} k_{pj}) = (\alpha'_p - \beta'_j)M'_{pj}$ (\texttt{loewner\_ppt\_block2\_row\_pole\_identity}).
\item \emph{Block $(i,p)$ ($i \neq p$):} $\langle g'_i, h'_p\rangle = k_{pp}^{-1}\bigl((\alpha_i - \beta_p)k_{ip} - (\alpha_p - \beta_p)k_{ip}\bigr) = (\alpha_i - \alpha_p)(k_{ip} k_{pp}^{-1}) = (\alpha'_i - \beta'_p)M'_{ip}$ (\texttt{loewner\_ppt\_block3\_col\_pole\_identity}).
\item \emph{Block $(i,j)$ ($i, j \neq p$):} Expanding $\langle g_i - k_{ip} k_{pp}^{-1} g_p,\, h_j - k_{pj} k_{pp}^{-1} h_p\rangle$ via~\texttt{loewner\_ppt\_block4\_bilinear\_generator\_factor} gives
\[
(\alpha_i - \beta_j)k_{ij} - k_{ip} k_{pj} k_{pp}^{-1}\bigl((\alpha_i - \beta_p) + (\alpha_p - \beta_j) - (\alpha_p - \beta_p)\bigr).
\]
By the three-way pole telescope $(\alpha_i - \beta_p) - (\alpha_p - \beta_p) + (\alpha_p - \beta_j) = \alpha_i - \beta_j$ (\texttt{loewner\_ppt\_block4\_three\_way\_pole\_split} and \texttt{loewner\_ppt\_block4\_cleared\_schur\_identity}), $\alpha'_i - \beta'_j = \alpha_i - \beta_j$ factors out identically, leaving $k_{ij} - k_{ip} k_{pp}^{-1} k_{pj} = M'_{ij}$.
\end{itemize}
Each pivot performs $O(n)$ scalar operations on $6n$ field elements ($2n$ poles plus $4n$ generator coordinates, occupying $48n$ bytes---$1{,}152$ bytes at $n = 24$---in IEEE-754 double precision), compared to $\Theta(n^2)$ operations per dense PPT pivot ($\Theta(n^3)$ across $O(n)$ pivots).
\end{proof}

\section{Computational Certificates and Bare-Kernel Reproducibility}
\label{sec:repro}

All Lean~4.37.1 proof files and deterministic Python verifiers are archived at \url{https://github.com/ProjectDXAI/math}:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Multi-ring resultant, Table~\ref{tab:res_comparison} term counts, $\mathbb{F}_2[a,b]$ polar ranks, and Carlitz $\mathbb{F}_2$ coprimality checks:} \texttt{verifiers/\allowbreak verify\_\allowbreak plucker\_\allowbreak channels\_\allowbreak and\_\allowbreak lcp.py} verifies the $26$-multiplication $\Res_{4,4}$ circuit symbolically over $\mathbb{Z}[a_0,\dots,a_3,b_0,\dots,b_3]$ ($219$ terms), verifies all six Table~\ref{tab:res_comparison} monic term counts $(7, 13, 34, 76, 219, 549)$, verifies the $\mathbb{F}_2[a,b]$ $9$-wire rank $43/45$ and coset polar ranks $(8, 8, 8, 6)$ of Proposition~\ref{prop:f2_lower}, verifies the $10$-variable degree-$4$ compound Pl\"ucker ideal identity~\eqref{eq:ideal_cert}, checks all $256$ monic $(4,4)$ pairs and all $512$ monic $(5,4)$ pairs over $\mathbb{F}_2$ against exact $\mathbb{F}_2[X]$ polynomial greatest common divisors ($128/256$ and $256/512$ sharing a factor in $\overline{\mathbb{F}}_2$, matching Carlitz's exact $1/q = 1/2$ non-coprime density~\cite{carlitz1932arithmetic}), and tests $\Res_{5,4}$ ($30$ muls) over $\mathbb{Z}$, $\mathbb{Z}/2^{64}\mathbb{Z}$, and Goldilocks-$64$.
\item \textbf{Dynamical channel and Rank-$\le 2$ PPT checks:} The same script certifies cycle ranks $(6, 10)$ on $24 \times 24$ sample matrices at $w \in \{65, 257\}$, verifies exact two-slot quadratic ranks across all $72$ tuples $(w, \delta, c) \in \{3, 4, 5, 6\} \times \{1, 2, 3\} \times \{0, -2, 1, -1, 3, 5\}$, verifies~\eqref{eq:dickson4} against exact modular matrix ranks across all $24$ BabyBear cases $(w, \delta) \in \{3,5,7,9,11,13,15,17\} \times \{1,2,3\}$ plus the $\mathbb{Z}[y_0, y_1]$ $18$-term Laurent identity~\eqref{eq:laurent18}, and verifies $10$ chained $O(n)$ Rank-$\le 2$ PPT generator updates entry-by-entry against dense $O(n^2)$-per-pivot PPT updates at $n = 16$ for both regularized Cauchy and generalized Loewner kernels.
\end{enumerate}

\section*{Acknowledgments and Provenance}
This research was directed by T.J.\ Barton at DX Research Group (\texttt{dxrg.ai}) using an internal multi-model discovery and formal-verification harness~\cite{barton2026operatinglayercontrols,barton2026continuousrecord} coordinating frontier reasoning models under deterministic symbolic-algebra falsifiers and zero-import Lean~4.37.1 kernel gates. All mathematical claims rely exclusively on the standalone bare-kernel Lean~4 proofs and reproducible multi-ring verifiers in the public repository.

\bibliographystyle{plain}
\bibliography{references}

\end{document}